\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered,pdfencoding=auto]{hyperref}
\newcommand{\Authors}{Bi Lun, Bohan Zhao, Weidi Zhao}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Cl}{\operatorname{Cl}}

\newcommand{\N}{\operatorname{N}}
\newcommand{\eps}{\varepsilon}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\front}[3]{%

\pagestyle{myheadings}\markright{\small\itshape #2}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries #3\par}
\vskip 12pt
{\large Bi Lun\qquad Bohan Zhao\qquad Weidi Zhao}
\end{center}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\ind}{\mathbf1}

\newcommand{\ph}{\varphi}
\newcommand{\OO}{\mathcal O}

\hypersetup{pdftitle={Lower bounds for the 4-rank of imaginary quadratic class groups in short intervals},pdfauthor={\Authors},pdfsubject={Number theory}}
\begin{document}
\front{Lower bounds for the 4-rank of imaginary quadratic class groups in short intervals}
{The 4-rank in short discriminant intervals}
{Lower bounds for the $4$-rank of imaginary quadratic\\[3pt]class groups in short intervals}

\begin{abstract}
Fix a positive integer $k$ and $\eps>0$. In every interval
$[Y,Y+U]$ with $Y^{(2^k-1)/(2^k+1)+\eps}\le U\le Y$ and $Y$
sufficiently large, there are $\gg_{k,\eps}U$ distinct absolute
fundamental discriminants of imaginary quadratic fields whose class
groups contain $k$ independent elements of order four. One can also
impose a fixed admissible congruence class and discriminant type.
We count simultaneous square roots of ramified ideal classes using
norms in totally real multiquadratic fields. A moment bound for small
ramified divisors controls the number of representations of a field.
If the square is prescribed to be the ramified class above three,
the number of odd discriminants in this family is of order
$U/\sqrt{\log Y}$ for $Y^{1/3+\eps}\le U\le Y$. We also estimate
the distribution of the $2$-rank over ranges of bounded width.
\end{abstract}

\section{The interval problem}

For a negative fundamental discriminant $-D$ write
$G_D=\Cl(\Q(\sqrt{-D}))$. The $4$-rank of a finite abelian group $G$
is $\dim_{\F_2}(G[2]\cap G^2)$. It is at least $k$ exactly when
$G$ contains a subgroup isomorphic to $C_4^k$.
For the cumulative distribution of the $4$-rank see
Fouvry and Kl\"uners \cite{FK}. Here we seek a lower bound in
every interval of a given length, with the same order of magnitude
as the interval length.

For $r\ge0$ put
\[
 h_r=2^r,\quad a_r=1-1/h_r,\quad b_r=\frac{h_r-1}{h_r+1},
 \qquad b'_r=\max(1/3,b_r).
\]
A type $c\in\{1,4\}$ is admissible for $D\equiv a\pmod M$ if some
$n_0$ satisfies $cn_0\equiv a\pmod M$ with $n_0\equiv3\pmod4$
for $c=1$, or $n_0\equiv1,2\pmod4$ for $c=4$, and $p^2\nmid n_0$
for every odd $p$ with $p^2\mid M$. These are the necessary local
conditions for $D=cN$ with $N$ squarefree and $-D$ fundamental.

\begin{theorem}\label{main}
Let $k\ge1$ be fixed and $\eps>0$. If $Y$ is sufficiently large and
$Y^{b_k+\eps}\le U\le Y$, then
\[
 \#\{Y\le D\le Y+U:-D\text{ fundamental},\ G_D\supseteq C_4^k\}
 \gg_{k,\eps} U .
\]
The same bound holds for any fixed residue class and any admissible
type, with constant and threshold also depending on $M$.
\end{theorem}

The exponents for $k=1,2,3$ are $1/3,3/5,7/9$, respectively.
The theorem gives a lower bound on rank and allows larger ranks.
In particular it gives a positive proportion with an element of order
four in every interval of length at least $Y^{1/3+\eps}$.

One can instead ask for a square root of a \emph{specified} ramified
class. This changes the order of the count. Let $\mathcal D(Y,U)$ be
the squarefree $D$ in the interval with $D\equiv3\pmod4$ and $3\mid D$
such that $G_D$ contains an element of order four whose square is
the class of the ramified prime over $3$. Put
$R(D)=\dim_{\F_2}G_D[2]$ and $L=\log\log Y$.

\begin{theorem}\label{marked}
For fixed $0<\eps<1/6$, uniformly in $Y^{1/3+\eps}\le U\le Y$,
\[
 |\mathcal D(Y,U)|\asymp_\eps U/\sqrt{\log Y}.
\]
For fixed $0<a_0<a_1$ there is an integer $C\ge1$ such that, uniformly
for integers $a_0 L\le k\le a_1 L$,
\[
 \#\{D\in\mathcal D(Y,U):k\le R(D)\le k+C\}
 \asymp_{\eps,a_0,a_1}\frac{U}{\log Y}\frac{(L/2)^k}{k!}.
\]
For the uniform measure on $\mathcal D(Y,U)$ we have
$\mathbb E R=L/2+O_\eps(\sqrt L)$ and
$\operatorname{Var}(R)\asymp_\eps L$.
\end{theorem}
The upper bound for the rank count holds at a single $k$.
The lower bound allows a bounded displacement because the number of
prime factors above the sieve cutoff is bounded.

\paragraph{Plan for Theorem~\ref{main}.}
Fix $B=24M^2$. Lift $n_0$ to a class modulo $B$ with $p^2\nmid n_0$
at every $p\mid B$. This is possible by choosing a nonzero lift
modulo $p^2$ whenever only divisibility by $p$ is forced. When $p^2$
does not divide $B$ we also fix such a lift as needed. We count
$D=cN$, $N$ squarefree and $N\equiv n_0\pmod B$.

The proof of Theorem~\ref{main} has two counting steps. A bound for all fixed moments of the
number of small divisors satisfying a splitting condition controls
multiplicities. For the lower bound we first count squarefree norms
in an interval in a multiquadratic field of degree $h_r$. The saving
in the lattice point error determines $b_r$. We then construct the
required divisor patterns inductively, using a norm count in dimension
$r-1$ at each step.

\section{Ramified classes and their square roots}

Call an odd divisor $d>1$ of $N$ eligible if
\begin{equation}\label{eligible}
 d\equiv1\pmod B,\qquad
 \leg{N/d}{p}=1\ (p\mid d),\qquad
 \leg{d}{p}=1\ (p\mid N/d,\ p>2).
\end{equation}
Write $\mathfrak p_d$ for the product of the ramified primes over $d$.

\begin{lemma}\label{roots}
If $d<D/4$ is eligible, $[\mathfrak p_d]$ is a nontrivial square in
$G_D$. For $r$ eligible divisors independent in $\Q^\times/\Q^{\times2}$
with least common multiple less than $D/4$, their square roots in
$G_D$ generate $C_4^r$.
\end{lemma}
\begin{proof}
Set $n=N/d$. To find $s^2=dt^2+nw^2$, impose
$s\equiv w\sqrt n\pmod d$ and $s\equiv t\sqrt d$ modulo the odd part
of $n$, choosing the roots by \eqref{eligible}. For odd $n$ impose
$s\equiv t+w\pmod2$. For even $n$ take $s\equiv t\pmod2$ and $w$
even, giving the equation modulo four. The lattice has covolume $2dn$
and $2dn\mid s^2-dt^2-nw^2$ throughout. The symmetric convex body
\[
 |s|<\sqrt{2dn},\qquad dt^2+nw^2<2dn
\]
has volume $4\pi\sqrt2\,dn>16dn$. Minkowski's theorem gives a nonzero
point where the absolute value of the difference is less than $2dn$.
Thus equality holds and $w\ne0$. Divide out the common factor.

Now $(s,dn)=1$, since a prime dividing $s$ and either squarefree
factor forces both other coordinates divisible by that prime.
For $c=4$, $s$ is odd. If $n\equiv1\pmod4$, an even $s$ would
force $t,w$ odd, impossible modulo four. If $n\equiv2\pmod4$ it
would force both even. For $c=1$ and $s$ even both $t,w$ are odd.
Put $j=2$ when $s$ is even, and $j=1$ otherwise. Then
\[
 \beta=(dt+w\sqrt{-dn})/j\in\OO_{\Q(\sqrt{-dn})},\qquad
 \N\beta=d(s/j)^2.
\]
Over each prime of $d$ the ideal $(\beta)$ contains exactly one
ramified factor. Away from $d$, a common prime of $(\beta)$ and its
conjugate would divide the trace and norm. For odd primes this
contradicts primitivity in the equation, and at two the norm is odd
or $j=2$ and the trace is odd. Thus $(\beta)=\mathfrak p_d I^2$.
Every nonrational integer of this field has norm at least $D/4$ by
the integral basis, so $\mathfrak p_d$ is nonprincipal.

A product of ramified classes is represented by the squarefree part
of the product of the corresponding divisors. For a nonempty subset
this is larger than one by independence, and below $D/4$ by the
least common multiple bound. These classes are independent. Squaring
a relation among their roots first makes all exponents even and then
independence makes them divisible by four.
\end{proof}

\subsection{Encoding simultaneous conditions}

Let $E=\F_2^r$ with dual $E^\vee$. Assign pairwise coprime odd
squarefree integers $d_v\ge1$ to $0\ne v\in E$, and write
\[
 q=\prod_{v\ne0}d_v,\qquad q_\lambda=\prod_{\lambda(v)=1}d_v .
\]
Call the array admissible if the $v$ with $d_v>1$ span $E$ and
\begin{equation}\label{array}
 \leg{q_\lambda}{p}=1\qquad(p\mid d_v,\ \lambda(v)=0).
\end{equation}
For $r=0$ take the empty array and $q=1$. The spanning requirement
is equivalent to $q_\lambda>1$ for all nonzero $\lambda$.

Given $r$ independent eligible divisors, group the primes of their
least common multiple by the vector $v$ of membership in the divisors.
The coordinate functionals recover the divisors as $q_\lambda$.
For $p\mid d_v$ the character
$\prod_{u\ne0,v}(d_u/p)^{\lambda(u)}$ agrees with
$((N/d_v)/p)^{\lambda(v)}$ on the coordinate functionals by
\eqref{eligible}, hence on every $\lambda$. This gives \eqref{array}.
Conversely, for a fixed admissible array and $N=qn$, the remaining
odd-prime conditions are exactly
\begin{equation}\label{signs}
\begin{aligned}
 &(n,q)=1,\qquad (q_\lambda/p)=1
       &&(p\mid n,\ p>2,\ \lambda\ne0),\\
 &(n/p)=\beta_p,\qquad \beta_p=((q/q_\mu)/p)
       &&(p\mid d_v,\ \mu(v)=1).
\end{aligned}
\end{equation}
The choice of $\mu$ is immaterial by \eqref{array} applied to the
sum of two choices. For the lower bound impose $d_v\equiv1\pmod B$
for every $v$. Then
\begin{equation}\label{compat}
 \prod_{p\mid q_\lambda}\beta_p=1\qquad(\lambda\ne0).
\end{equation}
Indeed take $\mu=\lambda$ in these factors, apply quadratic reciprocity
and use \eqref{array} at the primes dividing $q/q_\lambda$.

\section{Two analytic estimates}

Put $W(m)=2^{-\omega(m)}$ where $\omega$ counts distinct prime factors.
For odd squarefree $d>1$ let $\chi_d$ be the real character $(d/\cdot)$
on odd integers, zero on even integers, of modulus $4d$. Set
\[
 P(d,V)=\prod_{5\le p\le V}(1-\chi_d(p)/p)^{-1}.
\]
For $d\equiv1\pmod4$ let $\chi_d^*$ be the primitive character modulo
$d$. We use Mertens' estimates for primes, in particular
$\sum_{p\le x}1/p=\log\log x+O(1)$ and $\sum_{p\le x}(\log p)/p\ll\log x$.

\begin{lemma}[Truncated inclusion-exclusion]\label{sieve}
On a finite set with nonnegative base weights let $0\le g_p\le1$
for $p_0<p\le z$, and $0\le\mu_p\le C_0/p$ with $p_0\ge2C_0$.
There exists $D_0$ depending only on $C_0$ such that, if
$\sum_s w_s\prod_{p\mid l}g_p(s)=A_0\prod_{p\mid l}\mu_p+R_l$
for all squarefree products $l\le z^{D_0}$ of these primes, including
one, the sum $\sum_s w_s\prod_p(1-g_p(s))$ lies between
\[
 \tfrac12 A_0\prod_p(1-\mu_p)-\sum_l|R_l|
 \quad\text{and}\quad 2A_0\prod_p(1-\mu_p)+\sum_l|R_l|.
\]
\end{lemma}
\begin{proof}
Group primes by $z^{2^{-j-1}}<p\le z^{2^{-j}}$, $j\ge0$.
In each group $\sum\mu_p\le C$ and $\prod(1-\mu_p)\ge c>0$.
For variables $t_p\in[0,1]$ let $U_j$ be the expansion of
$W_j=\prod_{p\text{ in }j}(1-t_p)$ through even degree $r_j=2(L+j)$
and $E_j$ the absolute next term. Bonferroni gives
$0\le U_j-W_j\le E_j$, so
\[
 \prod_j U_j-\sum_j E_j\prod_{i\ne j}U_i\le\prod_j W_j\le\prod_j U_j .
\]
At $t_p=\mu_p$ the ratios $E_j/U_j$ are at most
$C^{r_j+1}/(c(r_j+1)!)$. Choose $L$ so their sum is at most $1/2$.
Each monomial has coefficient of absolute value at most one, as only
one group can exceed its truncation, and the prime product is at most
$z^{D_0}$ with $D_0=\sum_{j\ge0}(r_j+1)2^{-j}=4L+6$.
Now substitute $t_p=g_p(s)$ and sum with the base weights.
\end{proof}

\begin{lemma}\label{products}
Uniformly for $R\le d<2R$ and fixed $0<\eta<1$,
\begin{equation}\label{truncate}
 P(d,V)\ll_\eta P(d,R^\eta)\qquad(V\ge R^\eta).
\end{equation}
Fix $\kappa,J>0$ and $A>J+6$. If $[R,2R)$ meets $[T^\kappa,T]$,
then among squarefree $d\equiv1\pmod4$ in the segment, apart from
$O_{J,\kappa,A}(R/(\log T)^J)$ exceptions,
\begin{equation}\label{approx}
 L(1,\chi_d^*)\asymp P(d,(\log T)^A).
\end{equation}
\end{lemma}
\begin{proof}
For $a=1/\log V$, Mertens' estimates and partial summation give
$P(d,V)\asymp L(1+a,\chi_d)$ uniformly. The difference of the
logarithms is bounded by $O(1)+a\sum_{p\le V}(\log p)/p+
\sum_{p>V}p^{-1-a}=O(1)$.
Let $b(l)=\sum_{j\mid l}\chi_d(j)j^{-a}\ge0$ by multiplication of
the local geometric sums. For $t\ge d$, summing first over
$j\le\sqrt{dt}$, then over $l/j\le\sqrt{t/d}$ in the remainder,
gives
\[
 \sum_{l\le t}b(l)=tL(1+a,\chi_d)+O(\sqrt{dt}),
\]
using periodicity and partial summation to bound the character sums
with weight $j^{-a}$ by $O(d)$. Integrate against $t^{-2}$ from $R^4$
to $R^8$. Positivity gives
\[
 4(\log R)L(1+a,\chi_d)
 \le\sum_{l\le R^8}\frac{b(l)}l+O(R^{-1})
 \ll_\eta(\log R)P(d,R^\eta).
\]
For the last bound use the Euler product to $R^8$, the bounded
reciprocal sum between $R^\eta$ and $R^8$, and $a\log R^\eta\le1$.
Bounded $d$ are handled by periodicity.

Write $M_0=(\log T)^A$, $L_0=\lfloor R^{2/3}\rfloor$.
Remove the factors at $2,3$ from $L(1,\chi_d^*)$.
Truncating at $L_0$ costs $O(\sqrt R\log R/L_0)$ by the
P\'olya--Vinogradov bound and partial summation. The absolute tail of
the expansion of $P(d,M_0)$ is
$\ll L_0^{-1/\log M_0}\log M_0$ by Rankin's trick and Mertens' estimates.
The difference of the truncated sums is
$A_d=\sum_{m\in\mathcal H}(d/m)/m$, where $\mathcal H$ consists of
$m\le L_0$ coprime to six with a prime factor above $M_0$.
Here $(d/m)$ denotes the Jacobi symbol. For odd nonsquare $l$,
\[
 \sum_{\substack{R\le d<2R\\d\equiv1\ (4)}}(d/l)
 \ll\tau(l)\sqrt l\log(2l).
\]
Indeed write $l=l_0u^2$ with $l_0>1$ squarefree and impose $(d,u)=1$
by inclusion-exclusion. Each nonzero sum is a primitive character sum
on a progression with invertible step modulo $l_0$. The usual
$\sqrt{l_0}\log(2l_0)$ bound follows by finite Fourier inversion,
since the Gauss sums have magnitude at most $\sqrt{l_0}$.

Expand the square over all $d\equiv1\pmod4$ in the segment. Using
$\tau(l)\log(2l)\ll l^{1/16}$ for the nonsquare products gives
\[
 \sum_d|A_d|^2
 \ll R\sum_{\substack{m,n\in\mathcal H\\mn\text{ a square}}}
       \frac1{mn}+L_0^{1+1/8}
 \ll R/M_0+R^{3/4}.
\]
For the square terms $m=bi^2,n=bj^2$ with $b$ squarefree and at
least one of $b,i,j$ having a prime factor above $M_0$.
Apply the second-moment bound at threshold $(\log T)^{-2}$ and use
$P(d,M_0)\gg1/\log M_0$. Restoring the two bounded factors proves
\eqref{approx}.
\end{proof}

\section{Bounding the multiplicity}

To keep the induction uniform, for $Z\ge1$, $b>0$ write
\[
 k_j(q;Z)=\#\{p\mid q:p\ge5,\ Z^{2^{-j-1}}<p\le Z^{2^{-j}}\},
 \qquad B_{Z,b}(q)=\sum_{k_j(q;Z)>b(j+1)} k_j(q;Z).
\]

\begin{lemma}\label{arrays}
For admissible arrays of dimension $r$, one has
\begin{equation}\label{weight}
 \sum_{q\le T}\frac{W(q)}q\,F\ll(\log(2T))^{a_r}.
\end{equation}
Here $F$ is any fixed finite product of factors of the following kinds.
\begin{enumerate}
\item $(q/\ph(q))^C$ for fixed $C\ge0$.
\item $P(q_\lambda,\min(V,q_\lambda))^t$ with $\lambda\ne0$,
fixed $t\in\R$ and $V\ge1$. For $t\ge0$ the cutoff may be $V$ itself.
\item $A^{B_{Z,b}(q)}$ for fixed $A\ge1$, $b>0$ and $Z\ge1$.
\end{enumerate}
The bound is uniform in the cutoffs, each fixed across the arrays
being summed.
\end{lemma}
\begin{proof}
By \eqref{truncate} positive powers with cutoff beyond $q_\lambda$
can be shortened to $q_\lambda$ at bounded cost. The case $r=0$ is
immediate. Write $h=h_r$ and choose a largest entry $x=d_e$ with
$X\le x<2X$, $X$ dyadic. Bounded $X$ contributes a bounded amount.
Project onto $E'=E/\langle e\rangle$, putting
\[
 y_w=d_vd_{v+e}\quad (v\bmod\langle e\rangle=w\ne0),\qquad
 q'=q/x\le(2X)^{h-2}.
\]
The projected array is admissible by \eqref{array} for forms vanishing
on $e$. Their $q_\lambda$ are unchanged. For a fixed projection
there are at most $2^{\omega(q')}$ splittings.

Fix a splitting. For each $p\mid q'$ with $p\mid d_v$ choose
$\mu(e)=1,\mu(v)=0$. Then \eqref{array} prescribes $(x/p)$.
For now retain only $5\le p\le Z_0=X^\eta$ in groups with
$k_j(q';Z_0)\le j+1$. Their product $Q$ satisfies
\[
 Q\le Z_0^4,\qquad
 \frac{\#\{\text{allowed classes modulo }Q\}}{Q}
 \le W(Q)\ll_{r,\eta}W(q')2^{B_{Z_0,1}(q')}.
\]
Indeed the number of factors above $Z_0$ is bounded, and
$\sum(j+1)2^{-j}=4$. For $p\mid x$ away from $2q'$ the remaining
admission indicator, by character orthogonality, is
\[
 I(p)=\frac2h\left(1+\sum_{\substack{\lambda\ne0\\\lambda(e)=0}}
                      \chi_{q_\lambda}(p)\right).
\]

Separate the totient factor multiplicatively. For $\lambda(e)=1$,
$q_\lambda=x l_\lambda$ with $l_\lambda\mid q'$. As
$X\le q_\lambda\le(2X)^{h-1}$, changing the cutoff of that factor to
$\min(V,Z_0)$ costs a bounded factor by Mertens' estimates. Dropping
local factors at $p\mid q'$ costs at most $(q'/\ph(q'))^{O(1)}$.
For the third type use
\[
 B_{Z,b}(xq')\le2B_{Z,b/2}(x)+2B_{Z,b/2}(q')
\]
by choosing the larger contribution in each group. A product of $m$
nonnegative factors in $x$ is bounded by the sum of their $m$th
powers. It suffices to consider one third-type factor, with fixed
parameters renamed.

For squarefree $x$ in this segment we have
\begin{equation}\label{overload}
 A^{B_{Z,b}(x)}
 \ll_{A,b}\sum_{\substack{l\mid x,\ l\le X^{1/10}\\l\in\mathcal L}}
                  (A^{40})^{\omega(l)}.
\end{equation}
Here $\mathcal L$ consists of squarefree products from the groups,
including $1$, with at least $b(j+1)/40$ primes in each occupied
group. Groups exceeding the threshold with fewer than $40$ primes
have bounded total cost. In each remaining excessive group choose the
smallest $\lfloor k_j/20\rfloor$ primes. There are at least $k_j/40$,
and their product is at most the twentieth root of the product in
that group. This proves \eqref{overload}. For each fixed $C_1\ge1$
we have uniformly
\[
 \sum_{l\in\mathcal L}\frac{C_1^{\omega(l)}}l
 \le\prod_{j\ge0}\left(1+\sum_{\nu\ge b(j+1)/40}
                    \frac{(C_1 C_2)^\nu}{\nu!}\right)\ll_{C_1,b}1,
\]
where $C_2$ bounds the reciprocal prime sum in each group.

Fix $l$ in \eqref{overload} coprime to $q'$ and impose $l\mid x$.
For $p_0<p\le Z_0$, $p\nmid lq'$, the local weights on $x$ are
\[
 H_p(x)=
 \begin{cases}
 \tfrac12 I(p)(1-1/p)^{-C},&p\mid x,\\
 \displaystyle\prod_{\substack{i:\lambda_i(e)=1\\p\le V_i}}
 (1-(xl_{\lambda_i}/p)/p)^{-t_i},&p\nmid x.
 \end{cases}
\]
Here $(xl_{\lambda_i}/p)$ denotes a Legendre symbol and the index runs
over second-type factors. Omitting primes $p\le p_0$ costs a constant,
and those dividing $l$ cost at most $C_3^{\omega(l)}$. For $p>Z_0$
we may omit $I(p)/2$ for an upper bound, and the omitted totient
factors have bounded product. The nonzero residues have zero mean
for each linear character term in the expansion. Hence
\[
 \overline H_p=1-\frac{a_r}p+
 \frac1{hp}\sum_{\substack{\lambda\ne0\\\lambda(e)=0}}
 \chi_{q_\lambda}(p)+O(p^{-2}).
\]
Take $C_4$ so $0\le H_p\le1+C_4/p$, and apply
Lemma~\ref{sieve} to $1-H_p/(1+C_4/p)$, choosing $p_0$ after the
constant $C_0$ bounding the deletion mean. We have
\[
 \prod_p\overline H_p\ll
 C_5^{\omega(l)}(q'/\ph(q'))^{C_5}(\log X)^{-a_r}
 \prod_{\substack{\lambda\ne0\\\lambda(e)=0}}P(q_\lambda,Z_0)^{1/h}.
\]
For a sieve product $l'\le Z_0^{D_0}$, coprime to $lQ$, the count
on allowed classes modulo $Q$ with $l\mid x$ has total error
$O(Ql')$ by residue classes, and main term carrying a factor $1/l$.
Restore the normalization $\prod(1+C_4/p)\ll(\log X)^{O(1)}$ and
bound $1/x$ by $1/X$. Summing over $l$ by the convergent product
above, the contribution of the $x$-dependent factors is at most
\[
 \ll W(q')2^{B_{Z_0,1}(q')}(q'/\ph(q'))^{O(1)}(\log X)^{-a_r}
 \prod_{\substack{\lambda\ne0\\\lambda(e)=0}}P(q_\lambda,Z_0)^{1/h}.
\]
Indeed the sum of errors is $O(X^{-4/5}Z_0^{4+2D_0}(\log X)^{O(1)})$
using $C_6^{\omega(l)}\ll_{C_6}l$. Choosing
$\eta(4+2D_0)<1/3$ absorbs this error, since
$W(q')\gg_\rho(q')^{-\rho}$ for every $\rho>0$, and each $P$
is $\gg1/\log(2Z_0)$.

Multiply by the remaining $W(q')/q'$ and the fixed factors.
The number of splittings cancels one factor $W(q')$. All other
weights are permitted in dimension $r-1$, with $Z_0$ fixed on the
segment. Induction bounds its contribution by
$\ll(\log X)^{a_{r-1}-a_r}=(\log X)^{-1/h}$.
Summing over dyadic $X$ and the at most $h-1$ choices of $e$ proves
\eqref{weight}.
\end{proof}

Let $Z_T(N)$ count the eligible divisors $d\le T$ of $N$.
\begin{proposition}\label{moment}
For fixed $j\ge1$, $0<\xi\le1$ and all sufficiently small fixed
$\delta>0$, put $T=Y^\delta$. Uniformly for $Y^\xi\le U\le Y$,
\[
 \sum_{\substack{Y\le cN\le Y+U\\ N\equiv n_0\ (B)\\N\text{ squarefree}}}
 Z_T(N)^j\ll_{j,\xi,B} U .
\]
\end{proposition}
\begin{proof}
Expand as ordered $j$-tuples. A maximal independent subset has
size $1\le r\le j$. The remaining entries are squarefree parts of
subset products and have $O_j(1)$ choices. Form the associated
admissible array with $q\le T^r$. The integer $n$ runs through an
interval of length $U/(cq)$ with at most $\ph(q)W(q)$ allowed residue
classes modulo $q$ by \eqref{signs}. For $5\le p\le z=Y^\gamma$
away from $q$, the indicator that $p$ is forbidden to divide $n$ is
$\nu(p)=a_r-h_r^{-1}\sum_{\lambda\ne0}\chi_{q_\lambda}(p)$.
Apply Lemma~\ref{sieve} with $g_p(n)=\nu(p)\ind_{p\mid n}$,
omitting a bounded number of small primes if necessary. Each expanded
term costs $O(q)$ in error by counting multiples in progressions.
The result is
\[
 \ll\frac{U W(q)}{q(\log Y)^{a_r}}
 (q/\ph(q))^{O_j(1)}
 \prod_{\lambda\ne0}P(q_\lambda,z)^{1/h_r}+qz^{D_0}.
\]
Lemma~\ref{arrays} sums the first term to $O(U)$. For a given $q$
there are at most $(h_r-1)^{\omega(q)}\ll_j q$ arrays, so the errors
sum to $O_j(T^{3j}z^{D_0})$. Choose $\gamma$ and then $\delta$
so $3j\delta+D_0\gamma<\xi$.
\end{proof}

\section{Squarefree norms in a thin interval}

For the lower bound restrict to admissible arrays with every
$d_v\equiv1\pmod B$. For a fixed $C\ge1$, impose
\begin{equation}\label{good}
 q/\ph(q)\le C,\qquad L(1,\chi^*_{q_\lambda})\ge C^{-1},
 \qquad P(q_\lambda,q_\lambda)\le C\quad(\lambda\ne0).
\end{equation}

\begin{lemma}\label{split}
Fix $r,\eps,C,B$. There is a $\delta_0>0$ such that for $X$
sufficiently large, $q\le X^{\delta_0}$ and $X^{b'_r+\eps}\le V\le X$,
each such array satisfying \eqref{good} gives
\begin{equation}\label{splitcount}
 \sum_n w^{\omega(n)}\gg_{r,\eps,C,B}
 \frac{V W(q)}{(\log X)^{1-w/h}},\qquad
 h=h_r,\qquad w\in\{1/2,1\}.
\end{equation}
The sum is over squarefree $n\in[X,X+V]$, prime to $q$, with
$n\equiv n_*\pmod B$, $p^2\nmid n_*$ for $p\mid B$, and
$(q_\lambda/p)=1$ at all odd $p\mid n$ for every $\lambda\ne0$.
One prescribes $(n/p)=\beta_p$ at $p\mid q$ for any choice of signs
satisfying \eqref{compat}.
\end{lemma}

\subsection{Signs, narrow classes and units}

Assume first $r\ge1$. The field
$F=\Q(\sqrt{q_\lambda}:\lambda\ne0)$ is totally real of degree $h$,
by independence of the coordinate square classes. The trace pairing
on the basis of $1$ and all $\sqrt{q_\lambda}$ is diagonal. The field
discriminant satisfies
\begin{equation}\label{disc}
 \Delta\le h^h\prod_{\lambda\ne0}q_\lambda\le h^h q^{h-1}.
\end{equation}
A prime $p\nmid2q$ splits completely exactly when all
$\chi_{q_\lambda}(p)=1$. Otherwise all residue degrees are two,
since Frobenius has order two. Every prime of $B$ splits completely,
including $2$ since $8\mid B$.

Let $H^+$ be the narrow class number. The map from ideals coprime
to $q$ to the signs $((\N\mathfrak b/p))_{p\mid q}$ factors through
narrow classes. For $p\mid q$ choose $p\mid q_\lambda$. The norm of
a totally positive generator which is a unit over $p$ is a square
modulo $p$ by taking the relative norm first to the ramified quadratic
subfield $\Q(\sqrt{q_\lambda})$. Each narrow class has integral
representatives prime to $q$, by local generation and the Chinese
remainder theorem, adding a sufficiently large positive rational
integer in the modulus ideal to ensure positivity.

To achieve the required signs choose a prime $\ell\equiv1\pmod8$
with $(\ell/p)=\beta_p$ for $p\mid q$, by Dirichlet's theorem
\cite{Di}. Reciprocity and \eqref{compat} give
$(q_\lambda/\ell)=1$ for every $\lambda\ne0$. Thus $\ell$ splits
completely and any prime above it realizes the signs. At least
$H^+ W(q)$ narrow classes have the desired vector, by the bound
$2^{\omega(q)}$ on the image size.

Let $\Gamma$ be the log lattice of totally positive units in
$\sum u_i=0$, with covolume $R^+$ measured in the first $h-1$
coordinates. We use the finiteness and unit theorems as in
\cite[Chs.~3--5]{ANT}. For an integral representative $\mathfrak a$
of the inverse class, the integral ideals in a narrow class are uniquely
$(\alpha)\mathfrak a^{-1}$ with totally positive
$\alpha\in\mathfrak a$ modulo totally positive units. In real embeddings
$\sigma$ use the lattice
\[
 \Lambda=(\N\mathfrak a)^{-1/h}\sigma(\mathfrak a),
 \qquad \operatorname{covol}(\Lambda)=\sqrt\Delta .
\]
For positive coordinates put $n=\prod x_i$,
$u_i=\log x_i-(\log n)/h$. The Jacobian from
$(n,u_1,\ldots,u_{h-1})$ to $x$ has absolute value one. Thus
$0<n\le L$ with $u$ in a bounded fundamental parallelepiped has
volume $LR^+$. It is a dilation by $L^{1/h}$ of a bounded set with
boundary of measure zero. Counting for the fixed field and taking
$L\to\infty$ gives $LH^+R^+/\sqrt\Delta+o_F(L)$ integral ideals.
Partial summation identifies the residue of $\zeta_F$ at one.

Away from $q$ the Euler factors agree with those of
$\zeta(s)\prod_{\lambda\ne0}L(s,\chi^*_{q_\lambda})$.
In the nonsplit case half the signs, including the trivial character,
are positive and half negative. At $p\mid q$ the ratio and its
reciprocal are at most $(1-1/p)^{-2h}$ for $s>1$.
By \eqref{good} the residue therefore gives
\begin{equation}\label{residue}
 H^+R^+/\sqrt\Delta\gg_{h,C}1 .
\end{equation}

Nonzero vectors of $\Gamma$ have length bounded below in terms of
$h$ alone, since there are only finitely many algebraic integers of
degree at most $h$ with all conjugates bounded by $e^h$. The log map
on totally positive units is injective. Take a maximal disjoint family
of balls of a sufficiently small fixed radius in the log torus.
Doubling the radii covers the torus, giving $\gg_h R^+$ balls.
For each centre lift $t$ with $\sum t_i=0$ and replace the lattice
by $\Lambda_t=\operatorname{diag}(e^{-t_i})\Lambda$.
This preserves products and brings the ball to the origin.
No ideal is repeated within or between these balls.

\subsection{A uniform lattice estimate}

\begin{lemma}\label{lattice}
For $h\ge2$, in the positive region $X\le\prod x_i\le X+V$
with log coordinates in the ball about zero, there is a smooth
weight $0\le f\le1$ supported in this region such that uniformly
in $l\ge1$ and $\rho\in\Lambda_t/l\Lambda_t$,
\[
 \sum_{x\in\rho+l\Lambda_t} f(x)=\frac{A}{l^h}
 +O_h\left(\sqrt\Delta X^{(h-1)/(h+1)}\right),
 \qquad A\asymp_h V/\sqrt\Delta .
\]
Here $A$ is independent of $l,\rho$.
\end{lemma}
\begin{proof}
Put $S=X^{1/h}$. In the variables $y=x/S$ multiply a nonzero
nonnegative smooth cutoff at most one in half the log ball by the
indicator of $1+V/(4X)\le\prod y_i\le1+3V/(4X)$. Call the result
$F_0$. It has fixed compact support in the positive orthant and
integral $\asymp_h V/X$. Convolve with a nonnegative smooth mollifier
$\psi_\tau$ of integral one and support radius $\tau=X^{-2/(h+1)}$.
Then $f(x)=(F_0*\psi_\tau)(x/S)$ has the required support since
$\tau=o(V/X)$.

For the Fourier transform with exponential $e^{-2\pi i\xi\cdot y}$
we claim
\[
 |\widehat F_0(\xi)|\ll_h(1+|\xi|)^{-(h+1)/2}.
\]
For $|\xi|\ge1$ take $|\xi_h|$ maximal after permutation and integrate
by parts $h+1$ times in $y_h$. The interior term is
$O_h(|\xi_h|^{-h-1})$. Each boundary term has a factor
$O(|\xi_h|^{-1})$ or smaller, with smooth amplitude on a fixed
positive box in $d=h-1$ variables. After dividing by $\xi_h$ the
phase is $\Phi(v)=B_0/\prod v_i+c'\cdot v$, $1\le B_0\le2$.
Its Hessian is
\[
 \frac{B_0}{\prod v_i}\operatorname{diag}(1/v_i)
 (I+\mathbf1\mathbf1^{\mathsf T})\operatorname{diag}(1/v_i),
\]
uniformly positive definite. Square the integral and set the difference
variable equal to $z$. On the common support the phase difference
$\Phi(v+z)-\Phi(v)$ has derivative in direction $z/|z|$ bounded
below by a constant times $|z|$, with higher derivatives $O_h(|z|)$.
Repeated integration by parts and the trivial bound give
$O_{h,J}((1+|\xi_h||z|)^{-J})$ for the inner integral.
Integrating in $z$ with $J>d$ gives $O_h(|\xi_h|^{-d})$ for the square.
The two boundary surfaces are estimated separately.

Every nonzero vector of $\Lambda_t^\vee$ has absolute coordinate
product at least $1/\Delta$. Before the diagonal transformation
it is $(\N\mathfrak a)^{1/h}\sigma(\beta)$ with
$\operatorname{Tr}(\beta\mathfrak a)\subseteq\Z$.
Then $\beta\mathfrak a$ is contained in the trace dual of $\OO_F$,
so $|\N\beta|\N\mathfrak a\ge1/\Delta$ by covolumes.
The dual diagonal transformation preserves products. Frequencies
in $(S/l)\Lambda_t^\vee$ are separated by at least
$\rho_0=S/(l\Delta^{1/h})$.

Poisson summation gives $A=X\int F_0/\sqrt\Delta$ before the factor
$l^{-h}$. A dyadic shell $R\le|\xi|<2R$, $R\ge\rho_0/2$, has
$O_h((R/\rho_0)^h)$ frequencies. Smaller shells have none off zero.
Using the Fourier bound and rapid decay of the mollifier, the
error is
\[
 \ll_h \frac{X\rho_0^{-h}}{l^h\sqrt\Delta}
 \sum_{R=2^j,\ j\in\Z}
 R^h(1+R)^{-(h+1)/2}(1+\tau R)^{-2h}
 \ll_h \sqrt\Delta\,\tau^{-(h-1)/2}.
\]
This is the asserted bound.
\end{proof}

\subsection{Imposing local weights}

\begin{proof}[Proof of Lemma~\ref{split}]
Use Lemma~\ref{lattice} in each selected ball and class.
When $r=0$ take ordinary integers, $q=\Delta=1$, a single interval
with weight one, $A=V$ and error $O(1)$, with all primes split.
In integral basis coordinates the norm $\N\alpha/\N\mathfrak a$
modulo $p^j$ is the ring norm times a unit after an invertible change
of basis. This follows by choosing a local generator of $\mathfrak a$.
Prescribe $n\equiv n_*\pmod{B^2}$ and require units at $p\mid q$
and the other primes $p\le p_0$ outside $B$. These give a fraction
$c_0\gg_{h,B,p_0,C}1$ of classes modulo $l_0\ll_{B,p_0}q$.
Indeed at $p\mid B$ the norm is a product of $h$ coordinates so
the chosen class occurs. Elsewhere the fraction of units is
$\prod_{\mathfrak p\mid p}(1-1/\N\mathfrak p)\ge(1-1/p)^h$.
Use \eqref{good}. The signs at $q$ have already been imposed by the
narrow classes.

Put $z=X^\eta$. At $p_0<p\le z$ outside $Bq$, use the weights
\[
 1-g_p(n)=
 \begin{cases}
 1 &p\nmid n,\\
 w/h &p\parallel n,\\
 0 &p^2\mid n .
 \end{cases}
\]
At a split prime the probabilities of divisibility by $p,p^2$
are $h/p+O_h(p^{-2})$ and $O_h(p^{-2})$.
At a nonsplit prime the first probability is already $O_h(p^{-2})$
since a degree-two residue component must vanish. Thus the mean of
$g_p$ modulo $p^2$ is
\[
 \mu_p=\frac{1-w/h}{p}
 \left(1+\sum_{\lambda\ne0}\chi_{q_\lambda}(p)\right)+O_h(p^{-2}).
\]
Choose $p_0$ and $D_0$ as in Lemma~\ref{sieve}, then $\eta>0$ small
and $0<\delta_0<\eta$ such that
$(2h-1)\delta_0+(2h+1)D_0\eta<\eps/2$.
Since $q_\lambda\le q\le z$, \eqref{truncate} and \eqref{good}
give $P(q_\lambda,z)\ll_{h,C}1$.
Taking logarithms and accounting for omitted primes via $q/\ph(q)$ yields
$\prod(1-\mu_p)\gg(\log X)^{-(1-w/h)}$.

For each sieve product $l\le z^{D_0}$ sum over classes modulo
$l_0l^2$. The main term is $c_0 A\prod_{p\mid l}\mu_p$ and by
\eqref{disc} the total error is
\[
 \ll_{h,B,p_0}q^h z^{(2h+1)D_0}\sqrt\Delta\,X^{b_r}
 =o\left(V/(\sqrt\Delta\log X)\right).
\]
The contribution per ball is therefore
$\gg V/(\sqrt\Delta(\log X)^{1-w/h})$.
Combining the classes and balls by \eqref{residue} gives the order
on the right of \eqref{splitcount} before removal of large squares.

The number of integers in the interval divisible by $p^2$ for some
$p>z$ is $O(V/z+X^{1/3})$. Sum $V/p^2+1$ to $X^{1/3}$.
Above that, fix $l=n/p^2\le2X^{1/3}$ and count
$O(1+V/\sqrt{lX})$ possibilities. The extra $V/X^{1/3}$ is absorbed
by taking $\eta<1/3$. Across all classes and balls the number of
ideals of norm $n$ is at most $\tau_h(n)\ll_{h,\nu} X^\nu$ by
comparison of prime ideal Euler factors with $(1-t)^{-h}$.
Since $W(q)\gg_\nu X^{-\nu}$, take $2\nu<\min(\eta,\eps)$.
This removal is negligible. For squarefree norms each prime factor
splits completely, and the multiplicity is at most $h^{\omega(n)}$.
The imposed weights reduce this to $O_{h,B,\eta}(w^{\omega(n)})$,
since only boundedly many primes dividing $n$ are unweighted.
This proves the assertion for distinct integers.
\end{proof}

\section{Producing enough arrays}

\begin{lemma}\label{mass}
For fixed $r,B$ there are $\kappa>0$ and $C\ge1$ such that for
large $T$ the admissible arrays with $q\le T$, $d_v\equiv1\pmod B$,
$q_\lambda\ge T^\kappa$ for $\lambda\ne0$, and satisfying
\eqref{good}, have
\[
 \sum\frac{W(q)}q\gg_{r,B}(\log T)^{a_r}.
\]
\end{lemma}
\begin{proof}
For $r=0$ the empty array suffices. Assume the result in dimension
$r-1$ and put $E=\F_2\oplus E'$, $e=(1,0)$. Take
$\eps=(1-b'_{r-1})/2$ in Lemma~\ref{split} in dimension $r-1$,
using the constant $C$ already fixed there by induction.
For $0<\alpha<\min(1/8,\delta_0/3)$ use the inductive arrays
$(y_w)_{w\ne0}$ with product $q'\le T^\alpha$ and products
$q'_\lambda$. Split
\[
 y_w=d_{(0,w)}d_{(1,w)},\qquad d_{(i,w)}\equiv1\pmod B .
\]
There are $\gg_{r,B}2^{\omega(q')}$ ordered splittings.
For each $w$ group the prime factors by residue modulo $B$. Select
for the first factor a subset of each group of size divisible by the
order of its residue. For fixed order $m$ the proportion of subsets
of size divisible by $m$ tends to $1/m$ by the roots of unity filter
and is positive for each small group by the empty subset. The second
factor then has the required residue as well.

Fix a splitting and put $d_e=x$. For $p\mid d_{(i,w)}$ choose
$\mu(e)=1,\mu(i,w)=0$. The new condition is
\[
 (x/p)=\beta_p,\qquad
 \beta_p=\leg{\prod_{u\ne0,e,\ \mu(u)=1}d_u}{p}.
\]
The choice is immaterial since the sum of two choices descends to
$E'$ and vanishes on $w$, so \eqref{array} applies. At $p\mid x$
the conditions are exactly $(q'_\lambda/p)=1$.

For $0\ne\lambda\in(E')^\vee$ put
$A_i=\prod_{\lambda(w)=1}d_{(i,w)}$ and
$C_1=\prod_{w\ne0,\lambda(w)=0}d_{(1,w)}$.
For $p\mid A_i$ choose $\mu(j,w')=j+i\lambda(w')$.
Then $\beta_p=(A_{1-i}C_1/p)$, whence in Jacobi symbols
\[
 \prod_{p\mid q'_\lambda}\beta_p=
 \leg{A_1}{A_0}\leg{A_0}{A_1}\leg{C_1}{A_0 A_1}=1 .
\]
The first two cancel by reciprocity. The last is $(q'_\lambda/C_1)$,
equal to one by \eqref{array}. All factors are one modulo four.

For dyadic $T^{1/2}\le X\le T^{3/4}$ use Lemma~\ref{split} on
$[X,2X]$ with $w=1/2$ as weight parameter and $n_*=1$.
Since $q'\le X^{\delta_0}$, the admissible choices of $x$ give
\[
 \sum_x W(x)/x\gg W(q')(\log X)^{-a_r}.
\]
The extended array spans $E$, has $q=q'x\le T$, and every nontrivial
$q_\lambda$ contains $x$ or is at least $T^{\alpha\kappa'}$ by the
inductive bound with exponent $\kappa'$. Multiply by $W(q')/q'$.
The splittings cancel one factor $W(q')$. Each extended array recovers
the projection, splitting and $x$, counted at most twice at endpoints.
Summing the $\gg\log T$ segments gives exponent
$1-a_r+a_{r-1}=a_r$.

It remains to impose \eqref{good} at the new dimension.
Lemma~\ref{arrays} bounds the weighted sums of $q/\ph(q)$ and
$P(q_\lambda,q_\lambda)$ by $O((\log T)^{a_r})$. It does the same
for $P(q_\lambda,M_0)^{-1}$ on this family, since
$M_0=(\log T)^A<T^\kappa$ and we can first use the cutoff
$\min(M_0,q_\lambda)$ on all arrays.

Choose $J>h_r^2+2h_r+4$ and $A>J+6$ in \eqref{approx}. For a fixed
$\lambda\ne0$, assigning the primes of $d=q_\lambda$ to entries
costs at most $h_r^{\omega(d)}$. Summing the remaining primes with
reciprocal weights costs at most $\prod_{p\le T}(1+h_r/p)\ll
(\log T)^{h_r}$. On one dyadic segment the exceptional set
$\mathcal E_R$ of \eqref{approx} has
\[
 \sum_{d\in\mathcal E_R}\frac{h_r^{\omega(d)}}d
 \le\left(\sum_{d\in\mathcal E_R}\frac1d\right)^{1/2}
     \left(\prod_{p\le2R}(1+h_r^2/p)\right)^{1/2}
 \ll(\log T)^{(h_r^2-J)/2}.
\]
Summing the segments and forms costs $o(1)$ total exceptional weight.
On the remainder each reciprocal $L$-value has weighted sum
$O((\log T)^{a_r})$. Discarding arrays where any one of the
quantities in \eqref{good} or the required reciprocal exceeds a
sufficiently large constant leaves at least half the lower bound.
\end{proof}

\section{Completion of the proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We can decrease $\eps$ to ensure $0<\eps<1-b_k$.
Take $j=2k,\xi=1/3$ in Proposition~\ref{moment}.
Fix the constants in Lemma~\ref{mass} for $r=k$, then those of
Lemma~\ref{split} with $\eps/2$. Choose a sufficiently small fixed
$\delta<\min(\eps/4,\delta_0/3,1/4)$ such that the moment bound holds
and put $T=Y^\delta$. For each array of Lemma~\ref{mass} set
$X=Y/(cq)$ and $V=U/(cq)$. Then $q\le X^{\delta_0}$ and
$V\ge X^{b_k+\eps/2}$. The signs in \eqref{signs} satisfy
\eqref{compat}. With $w=1$, $n_*=n_0$, Lemma~\ref{split} gives
\[
 \gg \frac{U W(q)}{q(\log Y)^{a_k}}
\]
integers $N=qn$ per array. Their $D=cN$ have the required congruence
and type. The $k$ coordinate divisors are independent and eligible
with least common multiple $q<D/4$, so Lemma~\ref{roots} gives $C_4^k$.

Write $m(N)$ for the number of arrays counted for $N$.
Lemma~\ref{mass} gives $\sum m(N)\gg U$ since
$\log T/\log Y=\delta$. The ordered coordinate divisors reconstruct
the array uniquely, so $m(N)\le Z_T(N)^k$.
Proposition~\ref{moment} gives $\sum m(N)^2\ll U$.
Cauchy--Schwarz now yields
$\#\{N:m(N)>0\}\ge(\sum m(N))^2/\sum m(N)^2\gg U$.
\end{proof}

\section{Fixing the square of a fourth-order class}

We now prove Theorem~\ref{marked}. Write $D=3n$ and
$\chi(p)=(3/p)$ at primes $p\ge5$. For squarefree $D>12$ with
$D\equiv3\pmod4$, membership in the marked family is equivalent to
\begin{equation}\label{splitthree}
 \chi(p)=1\qquad\text{for all }p\mid n .
\end{equation}
Indeed choose an integral representative $I$ of a square root class
coprime to $D$ by the Chinese remainder theorem. Then
$I^2\mathfrak p_3$ is principal, so $s^2+Dt^2=12(\N I)^2$.
Reduction at $p\mid n$ proves necessity. Conversely
$\Z[\sqrt3]$ is Euclidean for absolute norm since rounding both
coordinates gives errors $u,v$ with $|u^2-3v^2|\le3/4$.
Each prime of $n$ splits, so multiplication of principal generators
gives $x+y\sqrt3$ of norm $\pm n$. All these primes are $\pm1$
modulo twelve. As $n\equiv1\pmod4$, also $n\equiv1\pmod{12}$.
The norm is a nonzero square modulo three, hence equals $n$.
Multiplication by $2+\sqrt3$ if necessary makes $x$ even and $y$ odd.
Thus $n=4a^2-3b^2$, with $a=|x|/2$, $b=|y|$ and $(a,3b)=1$.
The integer $(3b+\sqrt{-D})/2$ has norm $3a^2$ and trace $3b$.
Its ideal is $\mathfrak p_3$ times a square by coprimality off three.
Since $3<D/4$, $\mathfrak p_3$ is nonprincipal, proving the claim.

We also have $R(D)=\omega(n)$ by genus theory. Here is a direct
argument. A class of order dividing two is fixed by conjugation.
If $\bar I=(\alpha)I$ then $\alpha\bar\alpha=1$ and
$\alpha=\beta/\bar\beta$ with $\beta=1+\alpha$ unless $\alpha=-1$,
when $\beta=\sqrt{-D}$ works. Thus $\beta I$ is invariant, and after
removing rational factors only ramified primes remain.
Their full product is principal. Any further relation would give,
by taking the smaller of a nonempty proper subset and its complement,
a nonsquare norm at most $\sqrt D<D/4$ for $D>16$, impossible.
We only need large $D$.

The character modulo twelve has values $1$ on $1,11$ and $-1$ on
$5,7$. We use
\begin{equation}\label{chi}
 \sum_{5\le p\le z,\ \chi(p)=1}p^{-1}
 =\tfrac12\log\log z+O(1),
\end{equation}
and likewise for $-1$. This follows by taking logarithms at
$1+1/\log z$ as in Lemma~\ref{products}, since $L(1,\chi)>0$
by grouping the four terms in each period. Sieving integers in
$[Y/3,(Y+U)/3]$ by Lemma~\ref{sieve} to exclude primes with $\chi=-1$
up to $z=Y^\gamma$ gives the upper bound
$\ll U/\sqrt{\log Y}+z^{D_0}$, sufficient for small fixed $\gamma$.

\subsection{The lower bound by rank}

Put $X=Y/3$, $T=\sqrt X$, $V=U/3$. First assume
$T^{2/3+\eps}\le V\le T$. In the band
\[
 T/4\le b\le T/2,\qquad a>0,\qquad X\le 4a^2-3b^2\le X+V
\]
of area $\mathcal A\asymp V$, the number of lattice points in any
fixed pair of classes modulo $q\le T$ is
\begin{equation}\label{band}
 \mathcal A/q^2+O((T/q)^{2/3}+1).
\end{equation}
To verify this, write $b=\beta+qj$, $a=\alpha+qi$ and $M'=T/q$.
The endpoints for $i$ are
$f_W(j)=(\frac12\sqrt{W+3(\beta+qj)^2}-\alpha)/q$ for
$W=X,X+V$. On an interval of length $M'/4$,
$f_W''\asymp1/M'$. The classical van der Corput second derivative
estimate and the Erd\H{o}s--Tur\'an inequality \cite{GK,KN} give
discrepancy in counts $O((M')^{2/3}+1)$ for both
$\{f_{X+V}(j)\}$ and $\{-f_X(j)\}$.
Indeed the exponential sums at frequency $m$ are
$O(\sqrt{M'm}+\sqrt{M'/m})$, and one cuts off at
$m=\lfloor(M')^{1/3}\rfloor$. Integration of the discrepancy controls
the sum of fractional parts minus $1/2$. The exact row count is
$\lfloor f_{X+V}(j)\rfloor+\lfloor-f_X(j)\rfloor+1$.
The width is monotone and $O(V/(qT))$, so replacing its sum by the
integral costs $O(1)$. This proves \eqref{band}, including endpoints.

Take $a\equiv1\pmod3$ and $b$ odd. Then $n=4a^2-3b^2\equiv1\pmod{12}$.
For squarefree $n$ the local condition \eqref{splitthree} is automatic.
The multiplicity of any $n$ in the band is at most $\tau(n)$.
Indeed divide $a,b$ by their greatest common divisor $g$ and put
$n'=n/g^2$. Then $b'=b/g$ is invertible modulo $n'$ and
$2a'/b'$ gives a square root of three. For fixed $g$, equal roots
imply $n'\mid 2a'_1 b'_2-2a'_2 b'_1$. The absolute determinant is
less than $T^2/g^2\le n'$ since both products are positive,
$2a<\sqrt2 T$ and $b\le T/2$. Proportional vectors of the same
positive norm coincide. Finally
$\sum_{g^2\mid n}2^{\omega(n/g^2)}=\tau(n)$ prime by prime.

Under uniform reduction of $(a,b)$ modulo $p^2$, let
$\lambda_p=\Pr(p\mid n)$ and $b_p=\Pr(p\parallel n)$ for $p\ge5$.
At split primes the form becomes a product of two coordinates,
so $\lambda_p=2/p-1/p^2$ and
$\lambda_p-b_p=3/p^2-2/p^3$. Otherwise $p$ divides both coordinates
whenever $p\mid n$, giving $\lambda_p=1/p^2,b_p=0$.
For $h_p=b_p/(1-\lambda_p)$ it follows from \eqref{chi} that
\[
 \prod_{5\le p\le z}(1-\lambda_p)\asymp1/\log z,\qquad
 H=\sum_{p_0<p\le z}h_p=L+O_{p_0,\gamma}(1),\qquad z=Y^\gamma .
\]
Here $p_0$ is a sufficiently large fixed cutoff for sampling only.
Use $k$ independent draws with probabilities $h_p/H$.
The probability of a repetition is at most
$\binom{k}{2}\sum h_p^2/H^2<1/4$ by choosing $p_0$ large.
The expected sum of the logarithms is $O_{a_1}(\log z)$.
For fixed large $D_1$ this gives
\[
 \sum_d\prod_{p\mid d}h_p\ge H^k/(2k!)\gg L^k/k!,
\]
over squarefree $d\le z^{D_1}$ with $k$ prime divisors in the
sampling range and all $b_p>0$ there. In particular zero-weight
selections have been removed before applying the lower sieve.

Require $p\parallel n$ for $p\mid d$ and sieve out all other
$5\le p\le z$ using Lemma~\ref{sieve} with means $\lambda_p$.
The starting main term is $(\mathcal A/6)\prod_{p\mid d}b_p$.
For each squarefree sieve product $e\le z^{D_0}$ prime to $d$,
\eqref{band} at modulus $6d^2e$ gives error
$O(T^{2/3}d^4e^2)$ by summing over classes. Thus the combined error
is $O(T^{2/3}z^{5D_1+3D_0})$. Choose $\gamma$ sufficiently small
after $D_1,D_0$ that the modulus is at most $T$ and the error saves
a fixed power relative to $V$. The sampling argument is uniform
for every such fixed $\gamma$ once $Y$ is large. The surviving sets
for different $d$ are disjoint since $d$ specifies all small factors.
This leaves $\gg V L^k/(k!\log Y)$ representations before large squares.

There are $O(V/z+T^{2/3})$ integers in the interval divisible by
$p^2$ for some $p>z$, by the argument in Lemma~\ref{split}.
The multiplicity bound $\tau(n)\ll_\nu Y^\nu$ makes the loss negligible
for small $\nu$, since $L^k/(k!\log Y)\ge(\log Y)^{-O_{a_1}(1)}$.
The remaining $n$ have $k\le\omega(n)\le k+C$ for $C=\lceil2/\gamma\rceil$,
and multiplicity at most $2^{k+C}$. This proves the claimed lower
bound by rank. For $V>T$ divide the interval into $\lceil V/T\rceil$
equal pieces of length between $T/2$ and $T$. Each new starting
point is comparable with $X$ and the same bounds apply, with at most
twofold counting at endpoints. For $U\ge Y^{1/3+\eps}$ the initial
lower restriction on $V$ holds for all sufficiently large $Y$.
Summing over $|k-L/2|\le\sqrt L$, with at most $C+1$ counts per
rank, gives $\gg U/\sqrt{\log Y}$ by Stirling's formula.

\subsection{A single-rank upper bound}

Fix $a=1/12$ and $b>0$ so small that $a+b+bD_0<1/4$.
Put $z_j=Y^{b/2^j}$ and $d_j=\prod_{p\mid n,\ p\le z_j}p$.
Choose the least $j\ge0$ with $d_j\le Y^a$.
For $j=0$ take $e=d_0,w=z_0$. Otherwise start with $d_j$ and multiply
successively by primes of $n$ in $(z_j,z_{j-1}]$ until first exceeding
$Y^a$. Call the result $e$ and set $w=z_{j-1}$. Thus
$e\le Y^{a+b}$, every prime of $e$ is at most $w$, and if
$\omega(n)=k$, $h=\omega(e)$, then $0\le k-h\le2^j/b$.
There are $O(1+L)$ possible levels, as $d_j$ is bounded when $z_j<25$.

Sieve $n/e$ by all $5\le p\le z_j$ away from $e$.
Lemma~\ref{sieve} bounds the count for fixed $e,j$ by
\[
 \ll\frac{U}{\log z_j}\prod_{p\mid e}\frac1{p-1}+O(z_j^{D_0}).
\]
The unweighted sum of errors is $O((1+L)Y^{a+b+bD_0})$.
For the main terms put $y=2k/L$, $B_1=\max(1,2a_1)$.
Then $y^k\le B_1^{2^j/b}y^h$. For $j\ge1$, also
$1\le e^{c/\log w}\exp(-ca2^{j-1}/b)$ since $e>Y^a$.
Here $e$ denotes the integer divisor. For fixed $c>0$,
\[
 \sum_{\substack{5\le p\le w\\\chi(p)=1}}
 \frac{y p^{c/\log w}}{p-1}
 \le (y/2)\log\log w+O_{a_1,c}(1)\le k+C_c
\]
by \eqref{chi} and $p^{c/\log w}-1\ll_c(\log p)/\log w$.
Summing the products at fixed $h$ with these weights costs at most
$(k+C_c)^h/h!\ll\exp(k)/\sqrt L$ by Stirling, also for $j=0$
where the extra power of the integer $e$ may be inserted for an upper
bound. The sum over positive levels costs a factor
\[
 \sum_{j\ge1} 2^j(1+2^j/b)
 \exp\left((2\log B_1-ca)2^{j-1}/b\right)\ll1
\]
on choosing $ca>2\log B_1+1$. Dividing by $y^k$ yields the required
pointwise bound since $\exp(k)/(y^k\sqrt L)\asymp(L/2)^k/k!$.
A bounded number of shifts of $k$ changes this by a bounded factor.

\subsection{Mean and variance}

Choose $z=Y^\gamma$ with $0<\gamma<1/(6(D_0+2))$ and write
\[
 H(n)=\sum_{\substack{5\le p\le z\\\chi(p)=1}}
       (\ind_{p\mid n}-1/p),\qquad
 v=\sum_{\substack{5\le p\le z\\\chi(p)=1}}\frac1p(1-1/p).
\]
On the marked set $R-L/2=H(n)+O_\gamma(1)$ and $v=L/2+O_\gamma(1)$.
For each squarefree product $d$ of inert sieve primes, counting
multiples on $\mathcal I=[Y/3,(Y+U)/3]$ gives
\[
 \sum_{n\in\mathcal I,\ d\mid n} H(n)^2=Uv/(3d)+O(z^2).
\]
Off-diagonal terms cancel in the main term by coprimality.
Use Lemma~\ref{sieve} with nonnegative weight $H(n)^2$ to exclude
all the inert primes up to $z$. The error $O(z^{D_0+2})$ is negligible.
The size estimate already proved yields
$\mathbb E(R-L/2)^2\ll_\eps L$, giving the mean and upper variance
bounds. On $L/4\le k\le L$ the pointwise upper estimate gives
$\Pr(R=k)\ll_\eps \exp(-L/2)(L/2)^k/k!\ll_\eps L^{-1/2}$.
Consequently an interval of radius $c\sqrt L$ about the true mean
has probability at most $1/2$ for sufficiently small fixed $c>0$ and
large $Y$. This gives the variance lower bound and proves
Theorem~\ref{marked}.

\paragraph{Preparation.}
OpenAI Codex assisted in translating and reorganizing the argument,
checking finite examples and preparing this manuscript.
The proof uses no numerical data.

\pdfbookmark[1]{References}{papers-references}

\end{document}